\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Extremal cyclic orders of 2 by 2 matrix products},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 15A18, 15B48, 05A20, 11B83, 37P99},
  pdfkeywords={spectral radius, cyclic order, rearrangement inequality, nonnegative matrices, Collatz-type maps}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{lapStates}{19,31,21}{%
  \ifstrequal{#1}{logThree}{1.5849}{%
  \ifstrequal{#1}{longRatio}{1.6388}{%
  \ifstrequal{#1}{lowRatio}{1.6}{%
  \ifstrequal{#1}{rOne}{0.4500}{%
  \ifstrequal{#1}{rTwo}{-0.3058}{%
  \ifstrequal{#1}{rateHigh}{0.0406}{%
  \ifstrequal{#1}{rateLow}{-0.0334}{%
  \ifstrequal{#1}{ratesLength}{18}{%
  \ifstrequal{#1}{ratesMax}{0.0367}{%
  \ifstrequal{#1}{ratesMin}{-0.0275}{%
  \ifstrequal{#1}{ratesReal}{496}{%
  \ifstrequal{#1}{ratesWords}{1038}{%
  \ifstrequal{#1}{sixCount}{10}{%
  \ifstrequal{#1}{sixMax}{1.0225}{%
  \ifstrequal{#1}{sixMaxWord}{1,2,1,2,1,3}{%
  \ifstrequal{#1}{sixMin}{0.8582}{%
  \ifstrequal{#1}{sixMinWord}{1,1,1,2,3,2}{%
  \ifstrequal{#1}{sixOther}{0.5773}{%
  \ifstrequal{#1}{sixRatio}{5/3}{%
  \ifstrequal{#1}{sixValues}{5}{%
  \ifstrequal{#1}{thetaTwoOne}{1.5954}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}%
}

\providecommand{\valtable}[1]{%
  \ifstrequal{#1}{floors}{%
$2$ & $1$ & $1$ & $1.5849$ & $1.5954$ \\
$1$ & $2$ & $1$ & $1.5849$ & $1.5917$ \\
$3$ & $2$ & $2$ & $2.3219$ & $2.3311$ \\
$2$ & $3$ & $2$ & $2.3219$ & $2.3288$ \\
$4$ & $1$ & $2$ & $2.3219$ & $2.3305$ \\
$1$ & $4$ & $2$ & $2.3219$ & $2.3255$ \\
$6$ & $1$ & $2$ & $2.8073$ & $2.8120$ \\
$1$ & $6$ & $2$ & $2.8073$ & $2.8093$ \\
$5$ & $4$ & $3$ & $3.1699$ & $3.1755$ \\
  }{%
  \textbf{[MISSING TABLE: #1]}}%
}

\title[Extremal cyclic orders of 2 by 2 matrix products]{Extremal cyclic orders of 2 by 2 matrix products}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 26, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $9$ of $9$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif} and \url{https://mathdiscoveries.org/results/extremal-cyclic-orders-2-2-matrix-products}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Let $M$ be a nonnegative real $2\times2$ matrix and $D_i=\operatorname{diag}(s_i,t_i)$ be $n\ge3$ positive diagonal matrices, with $t_i/s_i$ nondecreasing in $i$. One explicit cyclic order maximizes trace and spectral radius of the product of the $D_iM$ if $\det M<0$, another one if $\det M>0$, and all agree if $\det M=0$. Under stated positivity and parity conditions we treat coupled odd-part maps with odd determinant and compatible offsets and the recurrence $x_{n+1}=\operatorname{odd}(ax_n+bx_{n-1}+c)$ with $a,b\ge1$ and $a+b$ odd, where $\operatorname{odd}(N)$ is the odd part of $N$. A pattern of positive halving counts admits a closed orbit for some positive odd multiple of the offsets exactly when its matrix product has spectral radius below 1. For three or more given steps, one ordering decides whether all orderings occur. For prescribed rational frequencies in these families we find all limits of growth rates if $\det M<0$ and the largest if $\det M>0$. For recurrence cycles our lower bound on mean halvings is sharp over all positive odd $c$ together. Companion page and archive: \url{https://mathdiscoveries.org/results/extremal-cyclic-orders-2-2-matrix-products}.
\end{abstract}

\maketitle

\section{Which cyclic order is best?}\label{sec:intro}
Multiply finitely many $2\times2$ matrices around a circle. The trace and the spectral radius of the
product do not depend on where one starts, but they can depend on the order of the factors.
For factors $D_iM$ with $M\ge0$ and positive diagonal $D_i$, the trace is the total weight of a two-state ring. The $D_i$ weight sites and $M$ couples neighbours. Only the sign of $\det M$ matters in choosing a maximizing order for fixed $D_i$.

\paragraph{Setting.}
Let
\[
 M=\begin{pmatrix}\alpha&\beta\\\gamma&\delta\end{pmatrix},
 \qquad D_i=\operatorname{diag}(s_i,t_i)\quad(1\le i\le n)
\]
with real $\alpha,\beta,\gamma,\delta\ge0$, real $s_i,t_i>0$ and $n\ge3$, numbered so that $t_1/s_1\le\dots\le t_n/s_n$. For an arrangement $g$ of $1,\dots,n$ around a circle put
\[
 X(g)=D_{g(1)}M\,D_{g(2)}M\cdots D_{g(n)}M,
\]
and let $Z(g)$ be the trace and $R(g)$ the spectral radius of $X(g)$. We write $\rho$ for the spectral radius.
Two cycles on the labels $1,\dots,n$ matter.
\begin{itemize}
\item Along $C^-$ two labels $i<j$ are neighbours exactly when $i+j=n$, or $i+j=n+2$, or $\{i,j\}=\{1,n\}$, or
$n$ is even and $\{i,j\}=\{\frac n2,\frac n2+1\}$.
\item Along $C^+$ they are neighbours exactly when $j-i=2$, or $\{i,j\}=\{1,2\}$, or $\{i,j\}=\{n-1,n\}$.
\end{itemize}
For $n=6$ these are $C^-=(1,6,2,4,3,5)$ and $C^+=(1,3,5,6,4,2)$. So $C^-$ puts low labels next to high ones, and $C^+$ puts similar
labels together.

\begin{proposition}\label{prop:cycles}
Let $n\ge3$. Some arrangement of $1,\dots,n$ has exactly the neighbours of $C^-$, and $1,3,5,\dots,6,4,2$ has exactly those of $C^+$.
\end{proposition}

\begin{proposition}\label{prop:same}
Let $M\ge0$, let $n\ge3$ and let $D_1,\dots,D_n$ be positive diagonal matrices, numbered in any way. If two arrangements have the same pairs of neighbours, they have the same $Z$ and the same $R$.
\end{proposition}

\begin{theorem}\label{thm:order}
Let $M\ge0$ with $\det M<0$, let $n\ge3$ and let $D_1,\dots,D_n$ be positive diagonal matrices with $t_i/s_i$ nondecreasing in $i$. Then $Z$ and $R$ are both largest at $C^-$.
\end{theorem}

\begin{theorem}\label{thm:orderpos}
Let $M\ge0$ with $\det M>0$, and let $n$ and $D_1,\dots,D_n$ be as in Theorem~\ref{thm:order}. Then $Z$ and $R$ are both largest at $C^+$.
\end{theorem}

\begin{proposition}\label{prop:orderzero}
Let $M\ge0$ with $\det M=0$, let $n\ge3$ and let $D_1,\dots,D_n$ be positive diagonal matrices. Then $Z$ and $R$ do not depend on the arrangement.
\end{proposition}
Other arrangements may tie with the best one. No general claim is made about the smallest values. Neither theorem holds in general for the opposite sign of $\det M$, as four factors show.

\begin{proposition}\label{prop:identity}
For every real $2\times2$ matrix $M$ and all real $s_a,t_a,s_b,t_b$ let $A=\operatorname{diag}(s_a,t_a)M$ and $B=\operatorname{diag}(s_b,t_b)M$. Then
\[
 \operatorname{tr}(ABAB)-\operatorname{tr}(AABB)=-\det(M)\,\beta\gamma\,(s_at_b-s_bt_a)^2 .
\]
\end{proposition}

\begin{theorem}\label{thm:exact}
Let $A$ and $B$ be as in Proposition~\ref{prop:identity}. Suppose that $M\ge0$, that $\beta\gamma>0$, that $s_a,t_a,s_b,t_b>0$ and that $t_a/s_a\ne t_b/s_b$.
If $\det M>0$, then $ABAB$ has a smaller trace and a smaller spectral radius than $AABB$. If $\det M<0$, both are larger.
So for the four factors $A,A,B,B$ the cycle $C^-$ is strictly worse than $C^+$ if $\det M>0$, and strictly better if $\det M<0$.
\end{theorem}

\paragraph{Two familiar cases.}
The next two readings of Theorems~\ref{thm:order} and~\ref{thm:orderpos} are substitutions. They are made on paper and are not part of the formal statements.
\begin{remark}\label{rem:ising}
Take $M=\bigl(\begin{smallmatrix}e^J&e^{-J}\\e^{-J}&e^J\end{smallmatrix}\bigr)$ and $D_i=\operatorname{diag}(e^{h_i},e^{-h_i})$. Then $Z(g)$ is the
partition function of an Ising ring with coupling $J$ and fields $h_{g(k)}$, and $\det M=2\sinh 2J$. If the given fields may be placed freely, the partition
function is largest along $C^+$ for $J>0$ and along $C^-$ for $J<0$.
\end{remark}
\begin{remark}\label{rem:reliability}
Take $M=\bigl(\begin{smallmatrix}1&1\\1&0\end{smallmatrix}\bigr)$, where $\det M=-1$, and $D_i=\operatorname{diag}(p_i,1-p_i)$ with $0<p_i<1$. Then $Z(g)$ is the
probability that no two neighbours on the circle fail, if item $i$ works with probability $p_i$ and the items are independent.
Theorem~\ref{thm:order} says that $C^-$ is the most reliable order. This is the theorem of Du and Hwang~\cite{duhwang} on consecutive-2-out-of-$n$ cycles.
\end{remark}

\paragraph{Integer maps.}
The question arose from cycles of integer maps that divide out powers of 2. For a positive integer $N$ let $\operatorname{odd}(N)$ be
$N$ divided by the largest power of 2 that divides it. We consider two families.
\begin{itemize}
\item[(B1)] $x'=\operatorname{odd}(ax+by+c)$, $y'=\operatorname{odd}(ex+dy+f)$ on pairs of positive odd integers, with
$M=\bigl(\begin{smallmatrix}a&b\\e&d\end{smallmatrix}\bigr)$, integers $a,d\ge0$ and $b,e\ge1$, $(a,d)\ne(0,0)$ and $\det M$ odd.
\item[(B2)] $x_{n+1}=\operatorname{odd}(ax_n+bx_{n-1}+c)$ on positive odd integers, with integers $a,b\ge1$, $a+b$ odd and
$M=\bigl(\begin{smallmatrix}a&b\\1&0\end{smallmatrix}\bigr)$.
\end{itemize}
For $a=2$ and $b=1$ the recurrence (B2) is a second-order relative of the $3x+1$ map. The article~\cite{companion} studies its cycles for $c=1$ and $c=-1$. The case $c=-1$ is not treated here.

A closed lap of length $L\ge1$ is a sequence of states, indexed modulo $L$, in which the map sends each state to the next one. A lap may repeat a shorter one.
Its halving word lists the numbers of halvings at the $L$ steps. The letters of (B1) are pairs $(w,v)$ of integers $w,v\ge1$ with
$D_{(w,v)}=\operatorname{diag}(2^{-w},2^{-v})$. Those of (B2) are integers $w\ge1$ with $D_w=\operatorname{diag}(2^{-w},1)$.
In terms of equations, for all $i$ modulo $L$,
\begin{align}
 \text{(B1)}&\quad 2^{w_i}x_{i+1}=ax_i+by_i+c,\quad 2^{v_i}y_{i+1}=ex_i+dy_i+f,\label{eq:lap1}\\
 \text{(B2)}&\quad 2^{w_i}x_{i+1}=ax_i+bx_{i-1}+c.\label{eq:lap2}
\end{align}

In (B1) fix integers $c_0,f_0\ge0$, not both $0$, with $c_0\equiv a+b$ and $f_0\equiv e+d$ modulo 2. In (B2) put $c_0=1$.
A word is \emph{realizable} if for some positive odd integer $N$ it is the halving word of a closed lap for the offset $c=Nc_0$, and $f=Nf_0$ in (B1).
The multiplier $N$ may depend on the word.

\begin{proposition}\label{prop:laps}
Let $a,d,c,f\ge0$ and $b,e\ge1$ be integers, with no other condition on them, and let $L\ge1$. For $i$ modulo $L$ let $x_i,y_i$ be positive odd integers and $w_i,v_i\ge0$ integers. Equations \eqref{eq:lap1} hold for all $i$ if and only if, for all $i$, $x_{i+1}=\operatorname{odd}(ax_i+by_i+c)$, $y_{i+1}=\operatorname{odd}(ex_i+dy_i+f)$, and $w_i,v_i$ are the exponents of 2 in $ax_i+by_i+c$ and $ex_i+dy_i+f$.
\end{proposition}

\begin{proposition}\label{prop:laptwo}
Let $a,b\ge1$ and $c\ge0$ be integers, with no other condition on them, and let $L\ge1$. For $i$ modulo $L$ let $x_i$ be positive odd integers and $w_i\ge0$ integers. Equations \eqref{eq:lap2} hold for all $i$ if and only if, for all $i$, $x_{i+1}=\operatorname{odd}(ax_i+bx_{i-1}+c)$ and $w_i$ is the exponent of 2 in $ax_i+bx_{i-1}+c$.
\end{proposition}

\begin{proposition}\label{prop:letters}
In both families, for offsets $Nc_0$ and $Nf_0$ with $N$ positive and odd, the halving word of every closed lap consists of letters.
\end{proposition}

For a word $w=l_1\cdots l_L$ let
\[
 P=P(w)=D_{l_L}M\cdots D_{l_2}M\,D_{l_1}M,\qquad Q=2^SP,
\]
where $S$ is the total number of halvings, that is, $\sum(w_i+v_i)$ in (B1) and $\sum w_i$ in (B2). The matrix $Q$ has integer entries.

\begin{theorem}\label{thm:real}
Consider a family (B1) or (B2). A word of $L\ge1$ letters is realizable if and only if $\rho(P)<1$. This holds if and only if both
\[
 \operatorname{tr}Q<2^S+(\det M)^L\quad\text{and}\quad|\det M|^L<2^S .
\]
\end{theorem}

\begin{theorem}\label{thm:one}
In either family let $L\ge3$ letters be given, repetitions allowed, and number them with $t/s$ nondecreasing. Then $\det M\ne0$. If $\det M<0$, then every ordering of them is realizable if and only if the ordering along $C^-$ is.
If $\det M>0$, the same is true of the ordering along $C^+$.
\end{theorem}
Here $t/s$ is the ratio of the diagonal entries of the letter, $2^{w-v}$ in (B1) and $2^w$ in (B2). The determinant is odd in (B1) and equals $-b$ in (B2), so it is never $0$.
Theorem~\ref{thm:one} replaces a search over all orderings by the test in Theorem~\ref{thm:real} for one of them.

\paragraph{Long words.}
Let $K$ be a finite nonempty set of letters, and let $\mu$ give each $k\in K$ a rational weight $\mu_k>0$ with $\sum_k\mu_k=1$. A word of length $L$ has frequencies $\mu$ if each $k$ occurs exactly $L\mu_k$ times.
Such words exist for the \emph{admissible} $L\ge1$, for which all $L\mu_k$ are integers. Put $\operatorname{rate}(w)=\frac1L\log_2\rho(P(w))$ and
\[
 r_k=\log_2\rho(D_kM),\qquad m(\mu)=\sum_{k\in K}\mu_kr_k,
\]
\[
 h(k,l)=\tfrac12\log_2\rho(D_kMD_lM) .
\]
Order $K$ by $t/s$, breaking ties arbitrarily, and for $0\le u\le1$ let $q(u)$ be the first letter at which the cumulative weight reaches $u$. Put
\[
 M(\mu)=\int_0^1h\bigl(q(u),q(1-u)\bigr)\,du .
\]
This is a finite sum. It pairs the lowest letters with the highest ones. A \emph{limit of rates} is a limit of $\operatorname{rate}(w_j)$ along words $w_j$ with frequencies $\mu$ and lengths tending to infinity.

\begin{theorem}\label{thm:neg}
In either family let $\det M<0$. Every word $w$ with frequencies $\mu$ satisfies
\[
 m(\mu)\le\operatorname{rate}(w)\le M(\mu),
\]
and the first inequality is strict exactly when two letters of $w$ have different $t/s$. The set of limits of rates is the whole interval $[m(\mu),M(\mu)]$. Hence no word with frequencies $\mu$ is realizable if
$m(\mu)\ge0$, and all are if $M(\mu)\le0$. If $m(\mu)<0<M(\mu)$, then realizable and unrealizable words with frequencies $\mu$ both exist at every admissible length above a bound that depends only on $M$, $K$ and $\mu$.
\end{theorem}

\begin{theorem}\label{thm:pos}
In either family let $\det M>0$. Every word $w$ with frequencies $\mu$ satisfies $\operatorname{rate}(w)\le m(\mu)$, with strict inequality exactly when two letters of $w$ have different $t/s$.
The number $m(\mu)$ is a limit of rates, and so the largest one. All words with frequencies $\mu$, of every length, are realizable if and only if $m(\mu)\le0$. If $m(\mu)>0$, unrealizable words with
frequencies $\mu$ exist at every admissible length above a bound that depends only on $M$, $K$ and $\mu$.
\end{theorem}
Only (B1) contains maps with $\det M>0$. For them we do not determine the other limits of rates.

\begin{theorem}\label{thm:floor}
Let $a,b\ge1$ be integers with $a+b$ odd, let $j=\lfloor\log_2(a+b)\rfloor$, and for integers $k\ge0$ let
\[
 r_k=\log_2\Bigl(a+\sqrt{a^2+4b\,2^k}\Bigr)-k-1,\qquad \theta(a,b)=j+\frac{r_j}{r_j-r_{j+1}} .
\]
Then $r_k=\log_2\rho\bigl(\operatorname{diag}(2^{-k},1)M\bigr)$ for all integers $k\ge0$, where $M$ is the matrix of (B2). For $k\ge1$ this is the number $r_k$ from above. Every cycle of positive odd integers of $x_{n+1}=\operatorname{odd}(ax_n+bx_{n-1}+c)$, for every positive odd $c$, satisfies
\[
 \frac SL>\theta(a,b),
\]
where $L$ is its length and $S$ its total number of halvings. For every real $\theta'>\theta(a,b)$ some positive odd $c$ has a cycle with $S/L<\theta'$.
\end{theorem}

\begin{theorem}[Collected statement]\label{thm:all}
The statements of Theorems~\ref{thm:order}, \ref{thm:orderpos}, \ref{thm:exact}, \ref{thm:real}, \ref{thm:one}, \ref{thm:neg}, \ref{thm:pos} and~\ref{thm:floor} and of Propositions~\ref{prop:cycles}, \ref{prop:same}, \ref{prop:orderzero}, \ref{prop:identity}, \ref{prop:laps}, \ref{prop:laptwo} and~\ref{prop:letters} all hold, each under its own hypotheses.
\end{theorem}
The floor in Theorem~\ref{thm:floor} is sharp for all positive odd $c$ together. For one fixed $c$ the smallest value of $S/L$ may be larger.
For $a=2$, $b=1$ and $c=1$ the bound $S/L>\log_23=\val{logThree}\ldots$ is proved in~\cite{companion}. Theorem~\ref{thm:floor} raises it to $\theta(2,1)=\val{thetaTwoOne}\ldots$ and allows every positive odd $c$.

\paragraph{How the proof goes.}
First, a limit and a change of basis in Section~\ref{sec:order} reduce the order theorems to a symmetric $M$ with positive entries. For symmetric $M$ Section~\ref{sec:var} writes $\ln\rho(X(g))$ as a maximum, over one number $p_k\in[0,1]$ for each factor, of terms $E(p_k,p_{k+1})$ for neighbours and terms for single factors. The mixed derivative of $E$ has the sign of $\det M$. So neighbours with similar values of $p$ are favoured if $\det M>0$, and neighbours with different values if $\det M<0$.
Second, the problem becomes one of choosing a tour with the largest total weight, which exchange arguments solve in Sections~\ref{sec:cycles} and~\ref{sec:order}. Third, Section~\ref{sec:laps} applies this to the integer maps, Section~\ref{sec:long} to long words, and Section~\ref{sec:floor} to the floor.

\paragraph{Related work.}
Tours of this kind are classical. If the costs form a symmetric Monge matrix, then $1,3,5,\dots,6,4,2$ is a shortest tour. This is Supnick's theorem~\cite{supnick}, which we know from~\cite[Theorem 2.1]{stripe} and~\cite[Theorem 3.1]{liang}.
With the sign of the costs reversed it is part (ii) of our Lemma~\ref{lem:tours}. For the costs $x_ix_j$ with real $x_1\le\dots\le x_n$ Yu~\cite[Theorems 1 and 2]{yu} finds the largest sum over neighbours along $C^+$ and the smallest along $C^-$.
Raposo~\cite[Theorem 1.5]{raposo} extends the first of these to products of $k$ consecutive positive terms, and notes an algebraic error in the proof in~\cite{yu}. Abramovich~\cite{abramovich}, whose abstract we read, has an early general result for the circular symmetrical order. We claim no novelty for the lemma and include a short proof.

For $M=\bigl(\begin{smallmatrix}1&1\\1&0\end{smallmatrix}\bigr)$, Theorem~\ref{thm:order} is due to Du and Hwang, as said in Remark~\ref{rem:reliability}. Deineko and Woeginger~\cite{deineko} proposed to derive it from Supnick's theorem, and Corominas~\cite{corominas} pointed out a flaw in that argument.
We compared these three papers from their abstracts only. The trace $Z(g)$ is not a sum over neighbours, so the tour theorem does not apply to it directly. The variational formula makes it applicable.
Liang~\cite[Theorem 1.5]{liang} also combines a variational principle with Supnick's theorem, for the principal eigenvalue of one operator on a cycle of $N$ sites whose potential is rearranged. De Luca and Zamboni~\cite[Propositions 3.7 and 3.9]{deluca} determine the
arrangements with the least and the largest regular cyclic continuants, for digits at least $2$, and Ramharter~\cite{ramharter}, read in abstract, treats extremal values of continuants. In those products a diagonal entry varies, and the factors are not of the form $D_iM$ with one $M$.

Laskawiec~\cite{laskawiec} studies mainly products of two matrices $A,B$ in which the frequencies are free. By~\cite[Theorem 2.2]{laskawiec} the left side of the identity in Proposition~\ref{prop:identity} is $-\det(AB-BA)$. If this determinant is positive and the matrices are real and diagonalizable with nonzero traces, the proof of~\cite[Corollary 5.4]{laskawiec} gives $\rho(\Pi)<\rho(A)^p\rho(B)^q$ for
every product $\Pi$ of $p\ge1$ factors $A$ and $q\ge1$ factors $B$. We added the condition on the traces, because $A=\operatorname{diag}(1,-1)$ and $B=\bigl(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\bigr)$ give equality for $\Pi=AB$. The result contains the inequality of Theorem~\ref{thm:pos} for words in two letters with different $t/s$. If $t/s$ agrees, the two matrices are proportional and equality holds.
Suppose that $\det A$ and $\det B$ are negative, that $A$ and $B$ have no common eigenvector, and that neither $A^2$ nor $B^2$ is $\varrho^2I$, where $\varrho$ is the joint spectral radius. By~\cite[Theorem 7.2]{laskawiec} a product that attains the largest normalized spectral radius and is not a power of a shorter one is then $A$, $B$ or $AB$, up to cyclic permutation.
The positive numbers of factors $A$ and $B$ are prescribed in~\cite[Theorem 9.7]{laskawiec}, which goes back to Jorgensen and Smith. For pairs that are co-parallel in the sense of~\cite{laskawiec} it finds the products with the largest spectral radius. Such pairs have positive determinants and $\det(AB-BA)<0$. The matrices $D_kM$ and $D_lM$ with $M\ge0$ never form such a pair, by Proposition~\ref{prop:identity}. Here the frequencies are prescribed, any number of letters is allowed, and the whole interval of limits is found for $\det M<0$.
Kozyakin~\cite{kozyakin} proves a Berger--Wang formula for products whose factors have frequencies within given bounds in every block of a fixed length. It holds in every dimension and does not evaluate the growth rate.

Let $T(x)=x/2$ if the numerator of $x$ is even and $T(x)=(3x+1)/2$ if it is odd. Lagarias~\cite{lagarias} shows that for every pattern of $n$ parities exactly one rational number $x$ with odd denominator satisfies $T^n(x)=x$ and has this pattern along $x,T(x),\dots,T^{n-1}(x)$. The least period of $x$ may be a proper divisor of $n$. He credits the theorem essentially to Böhm and Sontacchi~\cite{bohm}, who study only integer cycles. Theorem~\ref{thm:real} is an analogue for the maps above, where positivity becomes a condition on a spectral radius. We know~\cite{bohm} only through~\cite{lagarias}.
Simons~\cite{simons} studies cycles of a second-order recurrence that divides by 2 one step at a time. We know Clark's work on limits of second-order Collatz recurrences~\cite{clark} only from the zbMATH review. Clark~\cite{clark2006}, compared from the abstract only, claims periodicity of every integer solution of $y_{n+1}=\lceil a y_n\rceil-y_{n-1}$ for real $a$ with $|a|<2$, $a\notin\{0,\pm1\}$. Since $\lceil ay\rceil=-\lfloor-ay\rfloor$, this is the case $\lambda=-a$ of the conjecture stated by Akiyama and Mance~\cite[Conjecture 1.1]{akiyama}. We do not rely on the claim. Apart from the cases named above, Theorems~\ref{thm:order} and~\ref{thm:orderpos} and Theorems~\ref{thm:real} to~\ref{thm:floor} were not found in the searches logged with the formal files.

\section{A variational formula}\label{sec:var}
In this section $M=\bigl(\begin{smallmatrix}\alpha&\beta\\\beta&\delta\end{smallmatrix}\bigr)$ is symmetric with $\alpha,\delta\ge0$, $\beta>0$ and $(\alpha,\delta)\ne(0,0)$.
For $p\in[0,1]$ let $b_p$ be the law on $\{1,2\}$ with $b_p(2)=p$, and let $\eta(p)$ be its entropy, with $0\ln0=0$. For a law $\pi$ on $\{1,2\}^2$ that vanishes wherever $M$ does, put
$\Phi(\pi)=\sum\pi\ln(M/\pi)$, summed over the pairs with $\pi>0$. Define
\[
 E(p,q)=\sup_\pi\Phi(\pi)-\tfrac12\bigl(\eta(p)+\eta(q)\bigr),
\]
where $\pi$ runs over these laws with first marginal $b_p$ and second marginal $b_q$, and $E(p,q)=-\infty$ if there are none. Since $M$ is symmetric, $E(p,q)=E(q,p)$.
Let $\Omega$ be the set of $(p,q)\in(0,1)^2$ for which some such $\pi$ is positive wherever $M$ is. For $D=\operatorname{diag}(s,t)>0$ put $U_D(p)=(1-p)\ln s+p\ln t$.

\begin{proposition}\label{prop:var}
Let $n\ge1$, let $D_1,\dots,D_n$ be positive diagonal matrices and $X=D_1M\cdots D_nM$. With indices modulo $n$,
\[
 \ln\rho(X)=\max_{p\in[0,1]^n}\sum_{k=1}^n\bigl[E(p_k,p_{k+1})+U_{D_k}(p_k)\bigr],
\]
and the maximum is attained at a point with $(p_k,p_{k+1})\in\Omega$ for all $k$.
\end{proposition}
\begin{proof}
Let $A_k=D_kM$. The $A_k$ have the zero pattern of $M$, and a product of two such matrices is positive. So $X$ has positive off-diagonal entries, and there is a positive vector $u_1$ with $Xu_1=Ru_1$, where $R=\rho(X)>0$.
If $n\ge2$, put $u_n=A_nu_1$ and $u_k=A_ku_{k+1}$ for $k=n-1,\dots,2$. Then $A_ku_{k+1}=\lambda_ku_k$ for all $k$ modulo $n$, with $\lambda_1=R$, $\lambda_k=1$ otherwise and all $u_k$ positive. The matrices
\[
 Q_k(x,y)=\frac{A_k(x,y)\,u_{k+1}(y)}{\lambda_k\,u_k(x)}
\]
are stochastic and have the zero pattern of $M$.

Let $p\in[0,1]^n$, and let $\pi_k$ be a law as in the definition of $E(p_k,p_{k+1})$. Gibbs' inequality for $\pi_k$ and the law $b_{p_k}(x)Q_k(x,y)$ gives
\begin{equation}\label{eq:gibbs}
\begin{split}
 \Phi(\pi_k)-\eta(p_k)+U_{D_k}(p_k)\le\ln\lambda_k&+\sum_xb_{p_k}(x)\ln u_k(x)\\
 &-\sum_xb_{p_{k+1}}(x)\ln u_{k+1}(x).
\end{split}
\end{equation}
Sum over $k$. The terms with $u_k$ cancel, and $\sum_k\eta(p_k)=\frac12\sum_k(\eta(p_k)+\eta(p_{k+1}))$. The suprema over the $\pi_k$ are independent of each other, so the sum in the proposition is at most $\ln R$.

For equality, $Q_1\cdots Q_n$ is a stochastic matrix with positive off-diagonal entries. It has a positive stationary law $b_{p_1}$. Let $b_{p_{k+1}}=b_{p_k}Q_k$. This closes up after $n$ steps, every $p_k$ lies in $(0,1)$, and $\pi_k(x,y)=b_{p_k}(x)Q_k(x,y)$ gives equality in \eqref{eq:gibbs}. These $\pi_k$ are positive wherever $M$ is, so $(p_k,p_{k+1})\in\Omega$.
\end{proof}
This is the Gibbs variational principle for the pressure per period of an infinite chain with two states per site, along which $D_1,\dots,D_n$ repeat. For a ring of $n$ sites the principle gives $\ln\operatorname{tr}X$ instead.

\begin{lemma}\label{lem:sign}
If $(p,q)$ and $(p',q')$ lie in $\Omega$ with $p\le p'$ and $q\le q'$, then $[p,p']\times[q,q']\subset\Omega$. On $\Omega$ the function $E$ is twice continuously differentiable, and its mixed derivative $E_{pq}$ is negative if $\det M<0$ and positive if $\det M>0$.
\end{lemma}
\begin{proof}
A law with marginals $b_p,b_q$ is determined by $z=\pi(2,2)$. Its values are
\[
 A=z,\quad B=p-z,\quad C=q-z,\quad G=1-p-q+z
\]
at $(2,2),(2,1),(1,2),(1,1)$. The mixed derivative of $\frac12(\eta(p)+\eta(q))$ is zero, so it suffices to treat $V(p,q)=\sup\Phi$.

If $\delta=0$, then $z=0$ and $\Omega$ is given by $p,q>0$ and $p+q<1$. Here $V$ is explicit and $V_{pq}=-1/(1-p-q)$. If $\alpha=0$, then $z=p+q-1$, and $\Omega$ is given by $p,q<1$ and $p+q>1$. Here $V_{pq}=-1/(p+q-1)$. In both cases $\det M=-\beta^2<0$, and the claim on rectangles is clear.

Let $\alpha,\delta>0$. Then $\Omega=(0,1)^2$. For fixed $(p,q)$ the function $F(z)=\Phi(\pi)$ on the interval where $A,B,C,G>0$ has
\[
 F_z=\ln\frac{BC\,\alpha\delta}{AG\,\beta^2},\qquad F_{zz}=-\Sigma,\quad \Sigma=\frac1A+\frac1B+\frac1C+\frac1G .
\]
$F_z$ tends to $+\infty$ and $-\infty$ at the ends, so there is one maximizer, and it is a smooth function of $(p,q)$ by the implicit function theorem.
Since $F_{pq}=-\frac1G$, $F_{pz}=\frac1G+\frac1B$ and $F_{qz}=\frac1G+\frac1C$, we get at the maximizer
\[
 V_{pq}=F_{pq}-\frac{F_{pz}F_{qz}}{F_{zz}}=\frac1\Sigma\Bigl(\frac1{BC}-\frac1{AG}\Bigr)=\frac{\det M}{\beta^2\,AG\,\Sigma},
\]
where the last step uses $BC\,\alpha\delta=AG\,\beta^2$.
\end{proof}

Integrate $E_{pq}$ over a rectangle. For $(p,q),(p',q')\in\Omega$ with $p\le p'$ and $q\le q'$ this gives
\begin{equation}\label{eq:four}
 E(p,q')+E(p',q)\ \begin{cases}\ge E(p,q)+E(p',q')&\text{if }\det M<0,\\ \le E(p,q)+E(p',q')&\text{if }\det M>0,\end{cases}
\end{equation}
and both are strict if $p<p'$ and $q<q'$.

\section{Tours with the largest weight}\label{sec:cycles}
\begin{lemma}\label{lem:tours}
Let $n\ge3$ and let $c(i,j)=c(j,i)$ be real numbers for $1\le i,j\le n$.
\begin{enumerate}
\item[(i)] If $c(i,j')+c(i',j)\ge c(i,j)+c(i',j')$ whenever $i\le i'$ and $j\le j'$, then the sum of $c$ over the edges of a Hamiltonian cycle on $1,\dots,n$ is largest for $C^-$.
\item[(ii)] If the reverse inequality holds under the same conditions, it is largest for $C^+$.
\end{enumerate}
\end{lemma}
\begin{proof}
Order the labels as $a_1,\dots,a_n$, namely as $1,2,\dots,n$ in (ii) and as
\[
 1,\ n,\ n-1,\ 2,\ 3,\ n-2,\ n-3,\ 4,\ 5,\ \dots
\]
in (i). Let $C$ be the cycle with the edges $\{a_1,a_2\}$, $\{a_{k-1},a_{k+1}\}$ for $2\le k\le n-1$, and $\{a_{n-1},a_n\}$. In (ii) this is $C^+$. In (i) the edges $\{a_{k-1},a_{k+1}\}$ have the sums $n,n+2,n+2,n,n,n+2,\dots$, and the last edge is $\{\frac n2,\frac n2+1\}$ if $n$ is even and has the sum $n$ or $n+2$ if $n$ is odd. These $n$ edges are exactly the pairs in the definition of $C^-$, so $C=C^-$.
This also proves Proposition~\ref{prop:cycles}.

Let $\Gamma$ be any Hamiltonian cycle. We change it in steps that do not lower the sum, until it is $C$. Let $P_k$ be the path with the vertices $a_1,\dots,a_k$ and the edges $\{a_1,a_2\},\{a_1,a_3\},\dots,\{a_{k-2},a_k\}$. For $k=1$ it is one point, and for $k\ge2$ its ends are $a_{k-1}$ and $a_k$. Suppose that $\Gamma$ contains $P_k$.
Let $e=a_{k-1}$, or $e=a_1$ if $k=1$, and let $x=a_{k+1}$. If $k=n-1$, then $x$ is the only label outside the path, and $\Gamma=C$. If $e$ and $x$ are neighbours, $\Gamma$ contains $P_{k+1}$. Otherwise go around $\Gamma$ from $e$ away from the path. Let $f$ be the first label met, and let $d$ be the label after $x$. Then $f$ is outside the path, and $d$ is outside it or equal to $a_k$ with $k\ge2$. Reverse the segment from $f$ to $x$. This replaces the edges $\{e,f\},\{x,d\}$ by $\{e,x\},\{f,d\}$, leaves the path intact and changes the sum by
\[
 c(e,x)+c(f,d)-c(e,f)-c(x,d).
\]
In (ii) we have $e\le d$ and $x\le f$, so this is at least $0$. In (i) the labels outside the path form an interval. By the choice of the $a_k$, either $e$ is smaller than these labels and than $d$, and $x$ is the largest of them, or $e$ is larger than these labels and than $d$, and $x$ is the smallest of them.
So $e\le d$ and $f\le x$, or $d\le e$ and $x\le f$, and the change is again at least $0$. Now $\Gamma$ contains $P_{k+1}$.
\end{proof}

\section{Proof of the order theorem}\label{sec:order}
For $M\ge0$ all $X(g)$ are nonnegative and have the same determinant $\Delta=(\det M)^n\prod_i\det D_i$. A nonnegative $2\times2$ matrix with trace $Z$ and determinant $\Delta$ satisfies $Z^2\ge4\Delta$, and its spectral radius is
\begin{equation}\label{eq:radius}
 \rho=\tfrac12\bigl(Z+\sqrt{Z^2-4\Delta}\bigr).
\end{equation}
This increases strictly with $Z$, so $R(g)\le R(g')$ if and only if $Z(g)\le Z(g')$.

\paragraph{Symmetric matrices suffice.}
$Z(g)$ is a polynomial in the entries of $M$. Adding a small $\varepsilon>0$ to all entries keeps the sign of a nonzero determinant, so by continuity we may assume in Theorems~\ref{thm:order} and~\ref{thm:orderpos} that $M$ is positive.
Conjugation by $\operatorname{diag}(1,\sqrt{\beta/\gamma})$ commutes with all $D_i$ and makes $M$ symmetric without changing $\det M$, $Z$ or $R$. For symmetric $M$ the transpose of $X(g)$ is $MD_{g(n)}\cdots MD_{g(1)}$, so a reversal of $g$ changes neither $Z$ nor $R$. Nor does a rotation.
Arrangements with the same pairs of neighbours differ by a rotation and possibly a reversal. This proves Proposition~\ref{prop:same}, again by continuity.

\begin{proof}[Proof of Proposition~\ref{prop:orderzero}]
If $\det M=0$, then $M=uv^{\mathsf T}$ for some vectors, and $Z(g)=\prod_iv^{\mathsf T}D_iu$. This does not depend on $g$, and by \eqref{eq:radius} neither does $R(g)$.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:order} and~\ref{thm:orderpos}]
Let $M$ be positive and symmetric, so that $\Omega=(0,1)^2$. Let $g$ be an arrangement and $p\in(0,1)^n$ a maximizer in Proposition~\ref{prop:var} for $X(g)$. Let $v_1\le\dots\le v_n$ be the numbers $p_k$ in increasing order, with $p_k=v_{\sigma(k)}$ for a permutation $\sigma$.
Then
\[
 \ln R(g)=\sum_kE(v_{\sigma(k)},v_{\sigma(k+1)})+\sum_kU_{D_{g(k)}}(v_{\sigma(k)}).
\]
The first sum runs over the edges of a Hamiltonian cycle on $1,\dots,n$, with the weights $c(i,j)=E(v_i,v_j)$. By \eqref{eq:four} and Lemma~\ref{lem:tours} it is at most the sum over $C^*$, where $C^*=C^-$ if $\det M<0$ and $C^*=C^+$ if $\det M>0$.
In the second sum $U_{D_i}(p)=\ln s_i+p\ln(t_i/s_i)$. Since $\ln(t_i/s_i)$ and $v_i$ are nondecreasing in $i$, the rearrangement inequality bounds it by $\sum_iU_{D_i}(v_i)$. So
\[
 \ln R(g)\le\sum_{\{i,j\}\in C^*}E(v_i,v_j)+\sum_iU_{D_i}(v_i).
\]
Let $g^*$ be an arrangement along $C^*$. The right side is the value of the sum in Proposition~\ref{prop:var} for $X(g^*)$ at the point $p_k=v_{g^*(k)}$. Hence it is at most $\ln R(g^*)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:identity} and Theorem~\ref{thm:exact}]
Let $D_a=\operatorname{diag}(s_a,t_a)$, $D_b=\operatorname{diag}(s_b,t_b)$ and $\kappa=s_at_b-s_bt_a$. The commutator is
\[
 AB-BA=(D_aMD_b-D_bMD_a)M=\begin{pmatrix}0&\beta\kappa\\-\gamma\kappa&0\end{pmatrix}M,
\]
so $\det(AB-BA)=\beta\gamma\kappa^2\det M$. A $2\times2$ matrix $Y$ with trace $0$ has $\det Y=-\frac12\operatorname{tr}Y^2$. Hence
$\det(AB-BA)=\operatorname{tr}(AABB)-\operatorname{tr}(ABAB)$. The strict statements follow, with \eqref{eq:radius} for the spectral radius.
Finally let $D_1=D_2$ be the matrix with the smaller ratio $t/s$ and $D_3=D_4$ the other one. Then $C^-=(1,3,2,4)$ is the word $ABAB$ and $C^+=(1,3,4,2)$ is a rotation of $AABB$, up to the names of $A$ and $B$.
\end{proof}

\section{Closed laps}\label{sec:laps}
Since the $x_i,y_i$ are odd, \eqref{eq:lap1} and \eqref{eq:lap2} say that $w_i$ and $v_i$ are the exponents of 2 in the right sides, which are positive. No condition on the parity of the coefficients or on the determinant is used. This is Propositions~\ref{prop:laps} and~\ref{prop:laptwo}. For Proposition~\ref{prop:letters}, $a+b+Nc_0$ and $e+d+Nf_0$ are even, so each number of halvings is at least $1$.

Put $z_i=(x_i,y_i)^{\mathsf T}$ and $\kappa=(c,f)^{\mathsf T}$ in (B1), and $z_i=(x_i,x_{i-1})^{\mathsf T}$ and $\kappa=(c,0)^{\mathsf T}$ in (B2). For real unknowns the lap equations are equivalent to
\begin{equation}\label{eq:state}
 z_{i+1}=D_{l_i}(Mz_i+\kappa)\quad\text{for all }i\text{ modulo }L.
\end{equation}
Going around once gives $z_1=Pz_1+v$, where $v\ge0$ if $\kappa\ge0$, and $v\ne0$ if moreover $\kappa\ne0$.

\begin{lemma}\label{lem:parity}
Let $w$ be a word of $L\ge1$ letters. For given offsets the lap equations have exactly one real solution. For the offsets $c_0,f_0$ all its coordinates are quotients of odd integers. Moreover $\rho(P)\ne1$.
\end{lemma}
\begin{proof}
The equations form a square linear system with integer coefficients. All letters are at least $1$, so modulo 2 the left sides vanish. In (B1) the system splits into $L$ blocks with the matrix $M$, and $\det M$ is odd. In (B2) exactly one of $a,b$ is odd, and the system modulo 2 is a permutation of the unknowns.
So its determinant is odd. By Cramer's rule there is one solution, with odd denominators, and it can be reduced modulo 2. For the offsets $c_0,f_0$ the reduced equations say $M(x_i,y_i)^{\mathsf T}=M(1,1)^{\mathsf T}$ in (B1) and $ax_i+bx_{i-1}=1$ in (B2). Both have only the solution in which all unknowns are $1$, so the numerators are odd.

If $\rho(P)=1$, then $1$ is an eigenvalue of the nonnegative matrix $P$. An eigenvector $z_1$ and \eqref{eq:state} with $\kappa=0$ give a nonzero solution of the lap equations for the offsets $0$, which contradicts uniqueness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:real}]
The matrix $P$ has positive off-diagonal entries, so there is a positive row vector $\ell$ with $\ell P=\rho(P)\ell$. If the word is realizable, then $z_1=Pz_1+v$ with $z_1>0$, $v\ge0$ and $v\ne0$. Hence $(1-\rho(P))\,\ell z_1=\ell v>0$ and $\rho(P)<1$.

Conversely let $\rho(P)<1$. Then $\sum_{k\ge0}P^k=(I-P)^{-1}$ is positive. So the solution for the offsets $c_0,f_0$ has $z_1=(I-P)^{-1}v>0$, and by \eqref{eq:state} all $z_i$ are positive. By Lemma~\ref{lem:parity} its coordinates are quotients of positive odd integers. Let $N$ be the least common multiple of their denominators, which is odd.
Multiplied by $N$ the solution consists of positive odd integers, and it solves the lap equations for the offsets $Nc_0,Nf_0$.

For the second equivalence note that $\det P=(\det M)^L/2^S$ and
\[
 2^S\det(I-P)=2^S-\operatorname{tr}Q+(\det M)^L .
\]
So the two inequalities say that $\det(I-P)>0$ and $|\det P|<1$. By \eqref{eq:radius} the eigenvalues of $P$ are real, say $\lambda_-\le\lambda_+=\rho(P)$ with $|\lambda_-|\le\lambda_+$. If $\lambda_+<1$, both inequalities hold. Suppose they hold. Then $\lambda_+\ne1$, and $\lambda_+>1$ would give $\lambda_->1$ and $\det P>1$. So $\lambda_+<1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:one}]
For an ordering $w$ the matrix $P(w)$ is $X(g)$ for the arrangement $g$ that reads $w$ backwards. By Theorems~\ref{thm:order} and~\ref{thm:orderpos} and Proposition~\ref{prop:same} the ordering along $C^-$ or $C^+$, respectively, has the largest $\rho(P)$ among all orderings. Apply Theorem~\ref{thm:real}.
\end{proof}

\begin{example}\label{ex:six}
Let $a=2$ and $b=1$, and take the letters $1,1,1,2,2,3$ with $S/L=\val{sixRatio}$. Up to rotation there are $\val{sixCount}$ orderings, and $\rho(P)$ takes $\val{sixValues}$ values.
They range from about $\val{sixMin}$ for the word $\val{sixMinWord}$ to about $\val{sixMax}$ for $\val{sixMaxWord}$, the ordering along $C^-$. So some orderings are realizable, and the one along $C^-$ is not.
For the letters $1,1,2,2,2,3$ the largest value is about $\val{sixOther}$, and all orderings are realizable. The word $1,2,2$ is realized with $c=3$ by the cycle $\val{lapStates}$.
\end{example}

\section{Long words}\label{sec:long}
Here $M$ belongs to (B1) or (B2). As in Section~\ref{sec:order} we may replace $M$ by a symmetric matrix with the same determinant and the same values $\rho(P(w))$. It has $\beta>0$ and $(\alpha,\delta)\ne(0,0)$, so Section~\ref{sec:var} applies. Reversal does not change $\rho(P(w))$.
For $n=1$ and $n=2$ Proposition~\ref{prop:var} reads
\begin{align}
 r_k\ln2&=\max_p\bigl[E(p,p)+U_{D_k}(p)\bigr],\label{eq:one}\\
 2h(k,l)\ln2&=\max_{p,q}\bigl[2E(p,q)+U_{D_k}(p)+U_{D_l}(q)\bigr].\label{eq:two}
\end{align}
Fix maximizers $p_k$ in \eqref{eq:one} with $(p_k,p_k)\in\Omega$. At $p_k$ the derivative of $E(p,p)$ is $-\ln(t_k/s_k)$. So $p_k\ne p_l$ if $k$ and $l$ have different $t/s$.

\paragraph{The average of the one-letter rates.}
Let $w=l_1\cdots l_L$ have frequencies $\mu$. If all letters of $w$ have the same $t/s$, the matrices $D_{l_i}$ are multiples of one matrix, and $\operatorname{rate}(w)=m(\mu)$. Suppose that two of them have different $t/s$.

Let $\det M<0$. Use the point with the coordinates $p_{l_i}$ in Proposition~\ref{prop:var}. By Lemma~\ref{lem:sign} the pairs $(p_{l_i},p_{l_{i+1}})$ lie in $\Omega$. By \eqref{eq:four}, $2E(p,q)\ge E(p,p)+E(q,q)$, strictly if $p\ne q$. Two neighbouring letters have different $t/s$, so
\[
 \ln\rho(P(w))>\sum_i\bigl[E(p_{l_i},p_{l_i})+U_{D_{l_i}}(p_{l_i})\bigr]=L\,m(\mu)\ln2 .
\]

Let $\det M>0$. Then $M$ is positive and $\Omega=(0,1)^2$. Let $p\in(0,1)^L$ be a maximizer for $P(w)$. By \eqref{eq:four} and \eqref{eq:one},
\[
 \ln\rho(P(w))\le\sum_i\bigl[E(p_i,p_i)+U_{D_{l_i}}(p_i)\bigr]\le L\,m(\mu)\ln2 .
\]
If both are equalities, all $p_i$ are equal to one number that is a maximizer in \eqref{eq:one} for every letter of $w$. Then all letters of $w$ have the same $t/s$, which we excluded.

\paragraph{The upper end for $\det M<0$.}
Let $L$ be admissible and let $a_1,\dots,a_L$ be the letters of a word with frequencies $\mu$ in the order by $t/s$ that defines $q$. For $u$ between $(i-1)/L$ and $i/L$ we have $q(u)=a_i$ and $q(1-u)=a_{L+1-i}$, so
\begin{equation}\label{eq:pairs}
 L\,M(\mu)=\sum_{i=1}^Lh(a_i,a_{L+1-i}).
\end{equation}
Let $w$ be a word with frequencies $\mu$ and $p$ a maximizer for $P(w)$ with all $(p_i,p_{i+1})\in\Omega$. Let $v_1\le\dots\le v_L$ be the numbers $p_i$ in increasing order. Then $\sum_iE(p_i,p_{i+1})=\sum_jE(v_j,v_{\tau(j)})$ for a permutation $\tau$. If $\tau(j)=L+1-j$ for all $j<i$ but not for $j=i$, then
$\tau(i)<L+1-i=\tau(i')$ for some $i'>i$. Exchange the two values. By \eqref{eq:four} the sum does not decrease, and by Lemma~\ref{lem:sign} the new pairs lie in $\Omega$. After finitely many exchanges $\tau(j)=L+1-j$ for all $j$. The rearrangement inequality bounds the other terms. The terms for $j$ and for $L+1-j$ add up to a value of the bracket in \eqref{eq:two} with $k=a_j$ and $l=a_{L+1-j}$. Sum over all $j$ and divide by two. This includes the middle index of an odd $L$, whose own term is half a bracket. So
\begin{align*}
 \ln\rho(P(w))&\le\sum_j\bigl[E(v_j,v_{L+1-j})+U_{D_{a_j}}(v_j)\bigr]\\
 &\le\ln2\sum_jh(a_j,a_{L+1-j})=L\,M(\mu)\ln2 .
\end{align*}

\paragraph{Words made of blocks.}
\begin{lemma}\label{lem:blocks}
There is a constant $\chi\ge1$, which depends only on $M$ and $K$, such that for all words $B_1,\dots,B_J$ over $K$ of length at least $2$
\[
 \Bigl|\log_2\rho(P(B_1\cdots B_J))-\sum_{i=1}^J\log_2\rho(P(B_i))\Bigr|\le2J\log_2\chi .
\]
\end{lemma}
\begin{proof}
The products $Y=D_kMD_lM$ with $k,l\in K$ are positive. Let $\chi$ be the largest quotient of two entries of the same $Y$. A product $X$ of two or more matrices $D_kM$ has such a $Y$ as its last two factors, so entries of $X$ in one row differ at most by the factor $\chi$. Using the first two factors, we see the same for columns. Hence $\max X\le\chi^2\min X$, where $\max$ and $\min$ are taken over the entries.
For positive $X_1,\dots,X_J$ the entries of the product lie between $2^{J-1}\prod\min X_i$ and $2^{J-1}\prod\max X_i$. Since $2\min X\le\rho(X)\le2\max X$ for positive $X$, the claim follows.
\end{proof}

Let $w_{\rm b}(L)$ be the word that lists each $k\in K$ exactly $L\mu_k$ times in a row, and note that $\rho((D_kM)^n)=\rho(D_kM)^n$. If all $L\mu_k\ge2$, the lemma gives
\begin{equation}\label{eq:low}
 |L\operatorname{rate}(w_{\rm b}(L))-L\,m(\mu)|\le C .
\end{equation}
Here and below $C$ depends only on $M$ and $K$.
For $L\ge2$ form the pairs $(a_i,a_{L+1-i})$ with $i\le L/2$, and let $w_{\rm p}(L)$ consist of the blocks $(kl)^{n_{kl}}$, where $n_{kl}$ is the number of pairs equal to $(k,l)$. If $L$ is odd, take the last pair out of its block, drop that block if nothing is left, and put the pair and the middle letter into one more block of three letters. Compared with \eqref{eq:pairs} this changes the sum over the blocks by one of finitely many numbers, since $K^3$ is finite. There are at most $|K|^2+1$ blocks, and $\log_2\rho(P((kl)^n))=2n\,h(k,l)$. With \eqref{eq:pairs},
\begin{equation}\label{eq:high}
 |L\operatorname{rate}(w_{\rm p}(L))-L\,M(\mu)|\le C .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:neg}]
The inequalities are proved above. By them all limits of rates lie in $[m(\mu),M(\mu)]$. Let $L_0$ be the least admissible length. The words $w_{\rm b}(L_0n_1)w_{\rm p}(L_0n_2)$ with $n_1,n_2\ge2$ have frequencies $\mu$. By Lemma~\ref{lem:blocks}, \eqref{eq:low} and \eqref{eq:high}, their rates differ from
\[
 \frac{n_1m(\mu)+n_2M(\mu)}{n_1+n_2}
\]
by at most a constant divided by the length. So every point of the interval is a limit of rates.

By Theorem~\ref{thm:real} a word is realizable exactly when its rate is negative, and by Lemma~\ref{lem:parity} no rate is $0$. This gives the cases $m(\mu)\ge0$ and $M(\mu)\le0$. If $m(\mu)<0<M(\mu)$, then \eqref{eq:low} and \eqref{eq:high} show that $w_{\rm b}(L)$ is realizable and $w_{\rm p}(L)$ is not, for every large admissible $L$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pos}]
The inequality is proved above, and by \eqref{eq:low} the rates of $w_{\rm b}(L)$ tend to $m(\mu)$. If $m(\mu)\le0$, every rate is at most $0$ and hence negative. If $m(\mu)>0$, then $w_{\rm b}(L)$ is not realizable for every large admissible $L$.
\end{proof}

\begin{example}\label{ex:rates}
Let $a=2$, $b=1$, and let the letters $1$ and $3$ have the frequencies $\frac23$ and $\frac13$. Then $\val{rateLow}\le m(\mu)<0<M(\mu)=\frac13r_1+\frac23h(1,3)\le\val{rateHigh}$, so realizable and unrealizable words occur at every large length divisible by $3$.
At length $\val{ratesLength}$ there are $\val{ratesWords}$ words up to rotation. Of these $\val{ratesReal}$ are realizable, and the smallest and the largest rate are about $\val{ratesMin}$ and $\val{ratesMax}$.
\end{example}

\section{The floor for halvings}\label{sec:floor}
\begin{proof}[Proof of Theorem~\ref{thm:floor}]
Now $M=\bigl(\begin{smallmatrix}a&b\\1&0\end{smallmatrix}\bigr)$ and $\det M=-b<0$. For an integer $k\ge0$ the matrix $\operatorname{diag}(2^{-k},1)M$, which is $D_kM$ if $k\ge1$, has trace $a2^{-k}$ and determinant $-b2^{-k}$, and \eqref{eq:radius} gives the formula for $r_k$. Define $r(x)$ by the same formula for real $x$, and put $s(x)=\sqrt{a^2+4b2^x}$. Then
\[
 r'(x)=-\frac12-\frac a{2s(x)} .
\]
So $r$ is strictly decreasing and strictly convex. Its zero is $\log_2(a+b)$, since $1$ is then an eigenvalue and the product of the eigenvalues is negative. The number $a+b\ge3$ is odd and not a power of 2. Hence $1\le j<\log_2(a+b)<j+1$ and $r_j>0>r_{j+1}$.
Let $\ell$ be the affine function with $\ell(j)=r_j$ and $\ell(j+1)=r_{j+1}$. It is decreasing, and its zero is $\theta(a,b)$. By convexity $r_k\ge\ell(k)$ for all integers $k\ge1$.

Let a cycle with the odd offset $c>0$ have the halving word $w=w_1\cdots w_L$. It is a closed lap for $N=c$, so its rate is negative. With Theorem~\ref{thm:neg} for the frequencies of $w$,
\[
 0>\operatorname{rate}(w)\ge\frac1L\sum_ir_{w_i}\ge\frac1L\sum_i\ell(w_i)=\ell(S/L),
\]
and so $S/L>\theta(a,b)$.

Let $\theta'>\theta(a,b)$. Choose a rational $t\in(0,1)$ with $\theta(a,b)<j+t<\theta'$, and give the letters $j$ and $j+1$ the frequencies $1-t$ and $t$. Then $m(\mu)=\ell(j+t)<0$. By Theorem~\ref{thm:neg} some word with these frequencies is realizable. It belongs to a cycle for some positive odd $c$, and $S/L=j+t<\theta'$.
\end{proof}

For these $a,b$ and every positive odd $c$, the proof gives each cycle the stronger bound $\sum_ir_{w_i}<0$. For $a=2$ and $b=1$ the first values are $r_1\approx\val{rOne}$, $r_2\approx\val{rTwo}$ and $r_3=-1$. So the steps with more than one halving must outweigh those with one, if a step with $k$ halvings has the weight $|r_k|$. One step with three halvings outweighs two steps with one.

Since $r<\ell$ on $(j,j+1)$, we have $\ell(\log_2(a+b))>0$ and hence $\theta(a,b)>\log_2(a+b)$. Table~\ref{tab:floor} shows the gain from integer halvings. For $a=2$, $b=c=1$, the $36$-cycle in~\cite{companion} has $59$ halvings, so $S/L=\val{longRatio}\ldots$ exceeds the floor $\val{thetaTwoOne}\ldots$.
The bound alone does not suffice. For $a=2$, $b=1$ the word $1,1,2,2,2$ has $S/L=\val{lowRatio}>\theta(2,1)$, yet the lap solution has all entries negative for every positive odd $c$.

\begin{table}[!htb]\papertablefit{1}
\centering
\caption{The floor $\theta(a,b)$ for the mean number of halvings per step and the smaller number $\log_2(a+b)$, both rounded down to four decimal places.}
\label{tab:floor}
\begin{tabular}{rrrrr}
\toprule
$a$ & $b$ & $j$ & $\log_2(a+b)$ & $\theta(a,b)$ \\
\midrule
\valtable{floors}
\bottomrule
\end{tabular}
\end{table}

\paragraph{Scope.}
All factors $D_iM$ are $2\times2$ matrices, and apart from Proposition~\ref{prop:identity} the entries of $M$ are nonnegative. We make no general claim about the smallest values over cyclic orders.
Realizability allows an odd multiple of the offsets that depends on the word. We do not determine which words occur for a prescribed offset such as $c=1$. In particular we do not answer the question of~\cite{companion} whether the recurrence with $a=2$, $b=c=1$ has, for every even length from $12$ on, a cycle of that length that does not repeat a shorter one.
For $\det M>0$ the limits of rates below $m(\mu)$ are not determined.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Sign\penalty1000{}Det\penalty1000{}Decides\penalty1000{}Cyclic\penalty1000{}Order\penalty1000{}Maximizes\penalty1000{}Spectral} ($319$ declarations axiom-checked in the sealed snapshot, plus $27$ generated lemmas; $322$ declarations listed in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} gives the proof status of every tracked statement, with its Lean~4 declaration where it has one.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $9$ of $9$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $8$ of $8$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $16$ of $21$ ($76\%$) separately compared in pure-kernel Lean~4; $5$ written outside the comparison (the Lean files may also prove some of these).
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 16/16 exact (automated check only). Witnesses (SignDetDecidesCyclicOrderMaximizesSpectral/axioms.out): 15 of 15 binder-inhabitation checks and 3 standalone sanity checks checked by the kernel build.
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($31$ definitions, $16$ theorem signatures), $15$ of $15$ binder-inhabitation checks and $3$ standalone sanity checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/extremal-cyclic-orders-2-2-matrix-products}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Proposition~\ref{prop:cycles}: Some arrangement runs along each of the two cycles & Lean Kernel & \texttt{Sign\penalty1000{}Det\penalty1000{}Decides\penalty1000{}Cyclic\penalty1000{}Order\penalty1000{}Maximizes\penalty1000{}Spectral.\allowbreak{}extremal\_\allowbreak{}cycles\_\allowbreak{}exist} \\
Proposition~\ref{prop:same}: Trace and spectral radius depend only on the cycle & Lean Kernel & \texttt{Sign\penalty1000{}Det\penalty1000{}Decides\penalty1000{}Cyclic\penalty1000{}Order\penalty1000{}Maximizes\penalty1000{}Spectral.\allowbreak{}cycle\_\allowbreak{}determines\_\allowbreak{}product} \\
Theorem~\ref{thm:order}: Best cyclic order for a negative determinant & Lean Kernel & \texttt{Sign\penalty1000{}Det\penalty1000{}Decides\penalty1000{}Cyclic\penalty1000{}Order\penalty1000{}Maximizes\penalty1000{}Spectral.\allowbreak{}part\penalty1000{}A\_\allowbreak{}det\_\allowbreak{}neg} \\
Theorem~\ref{thm:orderpos}: Best cyclic order for a positive determinant & Lean Kernel & \texttt{Sign\penalty1000{}Det\penalty1000{}Decides\penalty1000{}Cyclic\penalty1000{}Order\penalty1000{}Maximizes\penalty1000{}Spectral.\allowbreak{}part\penalty1000{}A\_\allowbreak{}det\_\allowbreak{}pos} \\
Proposition~\ref{prop:orderzero}: No dependence on the order for determinant zero & Lean Kernel & \texttt{Sign\penalty1000{}Det\penalty1000{}Decides\penalty1000{}Cyclic\penalty1000{}Order\penalty1000{}Maximizes\penalty1000{}Spectral.\allowbreak{}part\penalty1000{}A\_\allowbreak{}det\_\allowbreak{}zero} \\
Proposition~\ref{prop:identity}: The four-letter identity & Lean Kernel & \texttt{Sign\penalty1000{}Det\penalty1000{}Decides\penalty1000{}Cyclic\penalty1000{}Order\penalty1000{}Maximizes\penalty1000{}Spectral.\allowbreak{}four\_\allowbreak{}letter\_\allowbreak{}identity} \\
Theorem~\ref{thm:exact}: The condition on the sign is exact & Lean Kernel & \texttt{Sign\penalty1000{}Det\penalty1000{}Decides\penalty1000{}Cyclic\penalty1000{}Order\penalty1000{}Maximizes\penalty1000{}Spectral.\allowbreak{}sign\_\allowbreak{}condition\_\allowbreak{}exact} \\
Proposition~\ref{prop:laps}: Lap equations and the coupled map & Lean Kernel & \texttt{Sign\penalty1000{}Det\penalty1000{}Decides\penalty1000{}Cyclic\penalty1000{}Order\penalty1000{}Maximizes\penalty1000{}Spectral.\allowbreak{}coupled\_\allowbreak{}lap\_\allowbreak{}iff\_\allowbreak{}map} \\
Proposition~\ref{prop:laptwo}: Lap equations and the recurrence & Lean Kernel & \texttt{Sign\penalty1000{}Det\penalty1000{}Decides\penalty1000{}Cyclic\penalty1000{}Order\penalty1000{}Maximizes\penalty1000{}Spectral.\allowbreak{}recurrence\_\allowbreak{}lap\_\allowbreak{}iff\_\allowbreak{}cycle} \\
Proposition~\ref{prop:letters}: Every number of halvings is at least one & Lean Kernel & \texttt{Sign\penalty1000{}Det\penalty1000{}Decides\penalty1000{}Cyclic\penalty1000{}Order\penalty1000{}Maximizes\penalty1000{}Spectral.\allowbreak{}lap\_\allowbreak{}word\_\allowbreak{}letters} \\
Theorem~\ref{thm:real}: Realizable words & Lean Kernel & \texttt{Sign\penalty1000{}Det\penalty1000{}Decides\penalty1000{}Cyclic\penalty1000{}Order\penalty1000{}Maximizes\penalty1000{}Spectral.\allowbreak{}part\penalty1000{}B\_\allowbreak{}realizable\_\allowbreak{}iff} \\
Theorem~\ref{thm:one}: One ordering tests whether all are realizable & Lean Kernel & \texttt{Sign\penalty1000{}Det\penalty1000{}Decides\penalty1000{}Cyclic\penalty1000{}Order\penalty1000{}Maximizes\penalty1000{}Spectral.\allowbreak{}part\penalty1000{}B\_\allowbreak{}one\_\allowbreak{}ordering} \\
Theorem~\ref{thm:neg}: Growth rates for a negative determinant & Lean Kernel & \texttt{Sign\penalty1000{}Det\penalty1000{}Decides\penalty1000{}Cyclic\penalty1000{}Order\penalty1000{}Maximizes\penalty1000{}Spectral.\allowbreak{}part\penalty1000{}C\_\allowbreak{}det\_\allowbreak{}neg} \\
Theorem~\ref{thm:pos}: Growth rates for a positive determinant & Lean Kernel & \texttt{Sign\penalty1000{}Det\penalty1000{}Decides\penalty1000{}Cyclic\penalty1000{}Order\penalty1000{}Maximizes\penalty1000{}Spectral.\allowbreak{}part\penalty1000{}C\_\allowbreak{}det\_\allowbreak{}pos} \\
Theorem~\ref{thm:floor}: Sharp floor for the mean number of halvings & Lean Kernel & \texttt{Sign\penalty1000{}Det\penalty1000{}Decides\penalty1000{}Cyclic\penalty1000{}Order\penalty1000{}Maximizes\penalty1000{}Spectral.\allowbreak{}part\penalty1000{}D\_\allowbreak{}sharp\_\allowbreak{}floor} \\
Theorem~\ref{thm:all}: Collected statement & Lean Kernel & \texttt{Sign\penalty1000{}Det\penalty1000{}Decides\penalty1000{}Cyclic\penalty1000{}Order\penalty1000{}Maximizes\penalty1000{}Spectral.\allowbreak{}det\_\allowbreak{}sign\_\allowbreak{}extremal\_\allowbreak{}cyclic\_\allowbreak{}orders\_\allowbreak{}and\_\allowbreak{}halving\_\allowbreak{}maps} \\
Proposition~\ref{prop:var}: Variational formula & Written & Not counted as an exact Lean claim; see the text (partial: \texttt{Sign\penalty1000{}Det\penalty1000{}Decides\penalty1000{}Cyclic\penalty1000{}Order\penalty1000{}Maximizes\penalty1000{}Spectral.\allowbreak{}value\_\allowbreak{}le\_\allowbreak{}log, Sign\penalty1000{}Det\penalty1000{}Decides\penalty1000{}Cyclic\penalty1000{}Order\penalty1000{}Maximizes\penalty1000{}Spectral.\allowbreak{}exists\_\allowbreak{}value\_\allowbreak{}eq\_\allowbreak{}log}) \\
Lemma~\ref{lem:sign}: Sign of the mixed derivative & Written & Not counted as an exact Lean claim; see the text (partial: \texttt{Sign\penalty1000{}Det\penalty1000{}Decides\penalty1000{}Cyclic\penalty1000{}Order\penalty1000{}Maximizes\penalty1000{}Spectral.\allowbreak{}pot\_\allowbreak{}four\_\allowbreak{}point\_\allowbreak{}neg, Sign\penalty1000{}Det\penalty1000{}Decides\penalty1000{}Cyclic\penalty1000{}Order\penalty1000{}Maximizes\penalty1000{}Spectral.\allowbreak{}pot\_\allowbreak{}four\_\allowbreak{}point\_\allowbreak{}pos}) \\
Lemma~\ref{lem:tours}: Tours with the largest weight & Written & Not counted as an exact Lean claim; see the text (partial: \texttt{Sign\penalty1000{}Det\penalty1000{}Decides\penalty1000{}Cyclic\penalty1000{}Order\penalty1000{}Maximizes\penalty1000{}Spectral.\allowbreak{}sum\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}is\penalty1000{}CMinus, Sign\penalty1000{}Det\penalty1000{}Decides\penalty1000{}Cyclic\penalty1000{}Order\penalty1000{}Maximizes\penalty1000{}Spectral.\allowbreak{}sum\_\allowbreak{}le\_\allowbreak{}of\_\allowbreak{}is\penalty1000{}CPlus}) \\
Lemma~\ref{lem:parity}: Parity of the solution & Written & Not counted as an exact Lean claim; see the text (partial: \texttt{Sign\penalty1000{}Det\penalty1000{}Decides\penalty1000{}Cyclic\penalty1000{}Order\penalty1000{}Maximizes\penalty1000{}Spectral.\allowbreak{}exists\_\allowbreak{}odd\_\allowbreak{}solution, Sign\penalty1000{}Det\penalty1000{}Decides\penalty1000{}Cyclic\penalty1000{}Order\penalty1000{}Maximizes\penalty1000{}Spectral.\allowbreak{}spec\penalty1000{}Radius\_\allowbreak{}word\_\allowbreak{}ne\_\allowbreak{}one}) \\*
Lemma~\ref{lem:blocks}: Words made of blocks & Written & Not counted as an exact Lean claim; see the text (partial: \texttt{Sign\penalty1000{}Det\penalty1000{}Decides\penalty1000{}Cyclic\penalty1000{}Order\penalty1000{}Maximizes\penalty1000{}Spectral.\allowbreak{}exists\_\allowbreak{}near\_\allowbreak{}pow, Sign\penalty1000{}Det\penalty1000{}Decides\penalty1000{}Cyclic\penalty1000{}Order\penalty1000{}Maximizes\penalty1000{}Spectral.\allowbreak{}exists\_\allowbreak{}grouped}) \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\section{Data availability and use of AI}
This paper's public repository contains the Lean statements and proofs, the audit and its receipt. The folder \texttt{paper/} contains \texttt{compute.py} and its helper module. The program computes the numbers in Examples~\ref{ex:six} and~\ref{ex:rates} for the recurrence (B2) with $a=2$ and $b=1$, and the lower bounds in Table~\ref{tab:floor}, rounded down.
The formal proof follows the same plan with some changes. It replaces $E$ by a dual expression for positive matrices. Matrices with a zero entry are treated by limits in Theorems~\ref{thm:order} and~\ref{thm:orderpos} and in the bound $\operatorname{rate}(w)\le M(\mu)$. The comparison of a word with its letters is direct, along eigenvectors, and includes such matrices. The formal proof reaches the interior limits of rates by exchanging two letters at a time.
Remarks~\ref{rem:ising} and~\ref{rem:reliability}, the examples, Table~\ref{tab:floor} and the inequality $\theta(a,b)>\log_2(a+b)$ are not among the compared formal statements.
AI systems generated and checked the manuscript and the formalization.
No human mathematician has yet refereed the proof.

\end{document}